\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks
\hypersetup{pdftitle={A single logarithm for almost everywhere convergence of planar spherical Fourier integrals}}
\newcommand{\A}{\mathcal A}
\newcommand{\LQ}{\mathcal L_Q}
\newcommand{\lin}{\mathcal T}
\newcommand{\one}{\mathbf 1}
\newcommand{\angles}{\mathbb T_\pi}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{\bfseries A single logarithm for almost everywhere
convergence of planar spherical Fourier integrals}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdfauthor={Ziming Wang}}
\begin{document}
\maketitle
\vspace{-2.2em}
\begingroup
\renewcommand\thefootnote{}
\endgroup
\begin{abstract}
A single logarithm in the localized Fourier energy suffices for almost
everywhere convergence of sharp disk partial integrals on $\R^2$ through
all real radii. We prove this for $f\in L^p(\R^2)$, $2\le p<4$,
answering the planar case of a question of Carbery and Soria
\cite[p.~322]{CS}. On a fixed annulus we bound the $L^2$ norm of the
maximum over $2^J$ radial increments by $C\sqrt J$. We group the depths
in the stopping argument of Peng, Tang and Zheng \cite{PTZ}.
A second choice of stopping depth and a bilinear estimate for bands
of different widths give a recursion with leading coefficient one
within each group.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}
Write $e(t)=\exp(2\pi i t)$ and take the Fourier transform with kernel
$e(-x\cdot\xi)$. For $f\in L^2(\R^2)$ define
$$
 S_R f(x)=\int_{|\xi|\le R}\widehat f(\xi)e(x\cdot\xi)\dd\xi.
$$
For a compactly supported function $g$ in $L^2$, the local regularity
in question is measured by
$$
 \mathcal E_\beta(g)=\int_{\R^2}|\widehat g(\xi)|^2
         (1+\log^+|\xi|)^\beta\dd\xi .
$$
Carbery and Soria \cite[Theorem~3]{CS} proved almost everywhere convergence
for $f\in L^p(\R^d)$, $d\ge2$ and $2\le p<2d/(d-1)$, under the
corresponding condition with $\beta=2$ on every smooth compactly supported
localization of $f$. Immediately after the theorem they asked whether
one could take $\beta=1$. See also Carbery \cite[Section~10]{Car}.
For restricted sequences of radii, a single logarithm already occurs
in Colzani, Meaney and Prestini \cite[Proposition~6 and Corollary~7]{CMP}.
Their counting hypothesis limits the number of allowed radii in successive
intervals. We treat all radii in the plane.

Peng, Tang and Zheng \cite[Theorem~1.1 and Corollary~1.2]{PTZ}
obtained convergence in the plane for every $\beta>1$. On a unit annulus
their maximal estimate costs $C_\eps(1+J)^{1/2+\eps}$ for $2^J$ radial
increments. Letting $\eps$ depend on $J$ would require control of
$C_\eps$. The loss in their argument occurs when a separate list of
cutoffs is used for each possible last dense depth
\cite[Section~4, (11)]{PTZ}. There are $J$ possible depths, and even a
small power of the list size then contributes to the leading term.

We use the same list estimate with a fixed exponent. We collect about
$\sqrt J$ successive depths into each group and pay for the list only
at the two stopping points. Between these points the main term has the
form of the original maximal function on a shorter radial grid. To retain
its coefficient, we separate angular interactions before estimating
the remaining increments. This requires control of products from two
different depths using a density hypothesis at the coarser of the two
radial widths.

\subsection{Main results}
Let $\A=\{\xi\in\R^2:1<|\xi|\le2\}$. Extend $g\in L^2(\A)$ by zero and set
$$
 P_u g(x)=\int_{1<|\xi|\le1+u}g(\xi)e(x\cdot\xi)\dd\xi,\quad 0\le u\le1.
$$
\begin{theorem}\label{th:grid}
For every integer $J\ge1$,
\begin{equation}\label{eq:grid}
 \norm{\max_{0\le k\le2^J}|P_{k2^{-J}}g|}_2\le C\sqrt J\,\|g\|_2.
\end{equation}
The maximum is over integers and the constant is absolute.
\end{theorem}

\begin{theorem}\label{th:ae}
Let $2\le p<4$ and $f\in L^p(\R^2)$. Suppose that for every
$\phi\in C_c^\infty(\R^2)$,
\begin{equation}\label{eq:local}
 \int_{\R^2}|\widehat{\phi f}(\xi)|^2(1+\log^+|\xi|)\dd\xi<\infty .
\end{equation}
Then $S_R f(x)\to f(x)$ for almost every $x$ as $R\to\infty$ through all
positive real numbers. For $p=2$ the conclusion also follows directly from
the global condition with $f$ in place of $\phi f$.
\end{theorem}
Theorem~\ref{th:ae} concerns local regularity. It leaves the question of
convergence for arbitrary unweighted $L^2$ data open.
For $p>2$ we use convolution with $\mathcal F^{-1}\one_{\{|\xi|\le R\}}$,
which belongs to $L^{p'}$ by its $O_R((1+|x|)^{-3/2})$ decay.
We do not assert optimality of the power in \eqref{eq:grid}.

\subsection{Organization}
Section~\ref{sec:list} records the local estimate of \cite{PTZ} with its
dependence on the list size. Section~\ref{sec:bilin} treats mixed widths.
Section~\ref{sec:stop} assigns each point to a single group of depths and
applies a second stopping rule. Section~\ref{sec:rec} uses a translated
angular partition to derive the recursion. Section~\ref{sec:conv} passes
to all radii and to the local hypothesis.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The symbols $\lesssim$ and $C$ allow absolute constants, with subscripts
for additional dependence. All norms without a domain are on $\R^2$.
\item At depth $l\ge0$ the radial grid is $\mathcal D_l=2^{-l}\Z\cap[0,1]$.
Write $w_l=2^{-l}$ and $L_l=2^{l/2}$. Squares of side $L_l$ belong to the
tiling $L_l(j+[0,1)^2)$, $j\in\Z^2$. The tilings need not be nested.
\item Beyond Section~\ref{sec:list}, angular directions are taken modulo
$\pi$ on $\angles=\R/(\pi\Z)$. An arc thus describes two sectors in the
frequency annulus. We write $g_D$ for restriction in angle to $D$.
\end{itemize}

\section{Local lists of radial cutoffs}\label{sec:list}

We recall the proof of Peng, Tang and Zheng \cite[Proposition~2.1]{PTZ}
at a fixed exponent. The point for the two applications in
Section~\ref{sec:stop} is that the cost depends on the number of distinct
radii on each square, independently of the depth of the ambient grid.
The variational input is the one-dimensional Fourier integral theorem
of Oberlin, Seeger, Tao, Thiele and Wright \cite[Theorem~1.2]{OSTTW}.

\begin{lemma}\label{lem:lists}
Fix an integer $l\ge0$. Assign to each square $Q$ of side $L_l$ a list
$\LQ\subset\mathcal D_l$ of at most $K$ points, $K\ge1$. The lists may
vary independently. With a zero maximum for empty lists,
$$
 \left(\sum_Q\int_Q\max_{u\in\LQ}|P_u g|^2\right)^{1/2}
 \lesssim K^{1/100}\|g\|_2.
$$
\end{lemma}
\begin{proof}
At depth zero the only possible cutoffs are $0$ and $1$, so Plancherel
suffices. At positive depth set $L=L_l$, $w=L^{-2}$ and $r=101/50$. For an ordered path denote by
$V^r_0$ the supremum of the $\ell^r$ norms of successive differences along
subsequences, including the jump from zero to the first chosen value.
Partition the full circle into $\lceil100L\rceil$ equal sectors $\theta$
and let $\nu_\theta$ be their central unit vectors. Then
\begin{equation}\label{eq:sector}
 \|V^r_0(P_u g_\theta:u\in\mathcal D_l)\|_2\lesssim\|g_\theta\|_2 .
\end{equation}
In fact, replacing $|\xi|\le1+u$ by $\xi\cdot\nu_\theta\le1+u$ on this
support only changes the multiplier in $1+u<|\xi|<1+u+w$, since
$2(1-\cos(\pi/(100L)))<w$. Write $E_u$ for the errors. Their Fourier supports are pairwise disjoint
up to null sets. Every index occurs at most twice in a list of successive
differences, whence
$$
 \|V_0^r(E_u)\|_2
 \le 2\left(\sum_u\|E_u\|_2^2\right)^{1/2}
 \le 2\|g_\theta\|_2 .
$$ For the flat cutoffs first invert the transverse variable
and apply \cite[Theorem~1.2]{OSTTW} in the remaining coordinate at $p=2$.
Here $r>2$ and $r'<2$. An initial cutoff at $-4$ supplies the initial jump.
Fubini and Plancherel then prove \eqref{eq:sector}, initially by smooth
approximation on the finite grid.

Choose real smooth angular multipliers $M_\theta$ equal to one on the respective
sectors of $\A$, supported in $1/2<|\xi|<3$ within angular distance $1/L$
of $\nu_\theta$. Rescaled smooth cutoffs give bounded overlap and symbol
derivatives of order $a\le2$ bounded by $C_a L^a$. If $x_Q$ is the center of
$Q$ and $\omega_Q=(1+|x-x_Q|/L)^4$, then
\begin{equation}\label{eq:weights}
 \sum_\theta\int\omega_Q|M_\theta h|^2\lesssim\|h\|_2^2
 \quad(\operatorname{supp} h\subset Q),\quad
 \sup_x\sum_Q\omega_Q(x)^{-1}\lesssim1.
\end{equation}
For the first estimate translate the center to zero. Plancherel and the
product rule for two derivatives in each coordinate separately bound the
left side by $C\sum_{j=1}^2\sum_{a=0}^2 L^{-2a}\|x_j^a h\|_2^2$.
The second estimate is lattice summation.

Order each nonempty list and pad it by repeating its last value to a common
power of two between $K$ and $2K$. Write the entries as $u_{Q,i}$ and put
$u_{Q,0}=0$. On $Q$, choose measurably the first index attaining the maximum and
absorb the phase in the dual test function. The binary expansion of that
index partitions the prefix into aligned dyadic blocks, with at most
one block of each length. The increment over a block $(a,b]$ is the
difference at the two entries with indices $a,b$. At one
fixed length, let $h_{Q,I}$ be a compactly supported $L^2$ test function
$h$ restricted to points of $Q$ using block $I=(a,b]$. At this fixed length the restrictions are disjoint almost everywhere,
so $\sum_{Q,I}\|h_{Q,I}\|_2^2\le\|h\|_2^2$. Write $F_{\theta,Q,I}=(P_{u_{Q,b}}-P_{u_{Q,a}})g_\theta$.
In the pairing against $F_{\theta,Q,I}$ we may replace $h_{Q,I}$ by
$M_\theta h_{Q,I}$, since the symbol is real and equals one on the
Fourier support of the increment. By \eqref{eq:weights},
$\sum_{\theta,Q,I}\|\omega_Q^{1/2}M_\theta h_{Q,I}\|_2^2\lesssim\|h\|_2^2$.
Cauchy--Schwarz therefore bounds the contribution by
$$
 C\|h\|_2
 \left(\sum_{\theta,Q}\int\omega_Q^{-1}\sum_I|F_{\theta,Q,I}|^2\right)^{1/2}.
$$
Within a square the nonempty radial intervals for these blocks are disjoint
and ordered. There are at most $K$ of them. Thus the inner sum is bounded
by $K^{1-2/r}V^r_0(P_u g_\theta:u\in\mathcal D_l)^2$, independent of $Q$.
Summing the inverse weights and using \eqref{eq:sector} bounds the norm at
one block length by $C K^{1/2-1/r}$. The sum over lengths costs at most
$C(1+\log K)K^{1/202}\lesssim K^{1/100}$.
\end{proof}

\section{Bilinear estimates at two depths}\label{sec:bilin}

At a fixed pair of depths many narrow bands can meet the output set of one
wider band. An estimate for each intersection separately would introduce
the number of such bands. Instead we sum the intersection measures inside
each rotated rectangle of \cite[Section~3]{PTZ} before using the density bound.

\begin{lemma}\label{lem:mixed}
Let $0<w\le1$, $\tau=2^{-l}\ge\sqrt w$ with $l\ge2$. Divide $\angles$
into $2^l$ equal arcs and choose two arcs $D,D'$ at cyclic index distance
two or three. Let $U_i,V_k\in L^2(\R^2)$. Suppose $\widehat U_i,\widehat V_k$ are supported in $\A$,
in directions $D,D'$ respectively, and each is confined to a radial
interval of length at most $w$. The intervals may all differ.
Assign to each $k$ at most one index $i(k)$. Let the measurable sets $B_{ik}$ be empty unless
$i=i(k)$, and for each $i$ assume the sets $B_{ik}$ are pairwise disjoint
in $k$. Suppose their union for each $i$ occupies at most a fraction
$\delta\in[0,1]$ of each square of a fixed tiling of side $0<L\le\tau/w$.
For finite lists,
\begin{equation}\label{eq:mixed}
 \sum_{i,k}\int_{B_{ik}} |U_i V_k|
 \lesssim\sqrt\delta
 \left(\sum_i\|U_i\|_2^2\right)^{1/2}
 \left(\sum_k\|V_k\|_2^2\right)^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\nu$ be a unit vector in the central direction of $D$.
For $y\in\R^2$ let $R_y$ have center $y$, side lengths $1/w,\tau/w$
in directions $\nu,\nu^\perp$, and area $V=\tau/w^2$.
The union of squares meeting $R_y$ has area at most $C V$, since $L$
does not exceed the shorter side. Therefore
$$
 \sum_{k:i(k)=i}|B_{ik}\cap R_y|\le C\delta V.
$$
Choose a translated and rescaled Schwartz window $\psi_y$ of modulus at
least one on $R_y$, with Fourier support in
$$
 |\zeta\cdot\nu|\le 10^{-5}w,\quad
 |\zeta\cdot\nu^\perp|\le10^{-5}w/\tau
$$
and $\int|\psi_y(x)|^2\dd y=C_0 V$. Such a window results from a fixed
smooth nonnegative even frequency bump of integral two supported in a
sufficiently small square about zero.

After multiplication by $\psi_y$ the radial widths are at most $Cw$.
Indeed both arcs lie within $4\pi\tau$ of $\nu$ modulo $\pi$, so on either
support $|\xi\cdot\zeta|\lesssim w$ and $|\zeta|^2\lesssim w^2/\tau^2\le w$.
The direction changes by less than $10^{-4}\tau$. Thus the sine of the
angle between points of the enlarged supports has modulus at least $c\tau$.
For each $u\in\R^2$ the intersection of the first enlarged support and the
translate by $u$ of the second has area at most $Cw^2/\tau$. For $u\ne0$
the map $\xi\mapsto(|\xi|,|\xi-u|)$ has absolute Jacobian at least $c\tau$
on this intersection and multiplicity at most two, by intersection of two
circles. For $u=0$ the intersection is empty.
More explicitly, if $F=\psi_y U_i$ and $G=\psi_y V_k$, Cauchy--Schwarz
on the intersection gives
$$
 |\widehat{F\overline G}(u)|^2\lesssim
 (w^2/\tau)\int_{\R^2}|\widehat F(\xi)|^2|\widehat G(\xi-u)|^2\dd\xi .
$$
Integrating in $u$ and using Tonelli and Plancherel gives
$$
 \norm{|\psi_y|^2 U_i\overline{V_k}}_2
 \lesssim w\tau^{-1/2}\|\psi_y U_i\|_2\|\psi_y V_k\|_2.
$$
Consequently the sum of the integrals on $B_{ik}\cap R_y$ is bounded by
$$
 Cw\tau^{-1/2}\sum_i\|\psi_y U_i\|_2
 \left(\sum_{k:i(k)=i}|B_{ik}\cap R_y|\right)^{1/2}
 \left(\sum_{k:i(k)=i}\|\psi_y V_k\|_2^2\right)^{1/2}.
$$
Use the density estimate, then Cauchy--Schwarz in $i$. We have
$w\tau^{-1/2}\sqrt V=1$ and each fine index occurs at most once.
Integration in $y$ counts every point on the left with weight $V$.
Cauchy--Schwarz in $y$ and the window normalization cancel this factor.
\end{proof}

\section{Two stopping rules}\label{sec:stop}
\subsection{A class of short radial intervals}
For nonnegative integers $m,c$ with $c<2^m$ let
$I_{m,c}=(c2^{-m},(c+1)2^{-m}]$. These intervals refer to the variable
$|\xi|-1$. Given $J\ge1$ let
$$
 a(m,J)=\max(0,\lceil m/2\rceil-4J).
$$
Define $M(J)$ as the supremum of
\begin{equation}\label{eq:class}
 \|g\|_2^{-1}
 \norm{\max_{0\le j\le2^J}
 |P_{c2^{-m}+j2^{-(m+J)}}g|}_2
\end{equation}
over all $m,c$ above and all nonzero $g$ supported in the indicated radial
interval and an arbitrary arc of length at most $\pi 2^{-a(m,J)}$ in
$\angles$. At depth zero this allows the full direction circle. In particular
$m=c=0$ includes \eqref{eq:grid}. Dyadic decomposition of each prefix gives
$M(J)\le J+1$ since the increments of any one block size are orthogonal
before selection. Keeping a restriction in angle in \eqref{eq:class} will
allow us to count angular levels in terms of $J$ alone.

We describe a decomposition used twice below. With a common origin divide
$\angles$ into dyadic arcs. Begin with the entire circle paired with itself.
Subdivide a pair into all four pairs of children whenever the two arcs are
equal or adjacent, stopping at some terminal depth. Record each ordered pair
when it first becomes nonadjacent. Such arcs have cyclic index distance
two or three. Each arc at a given depth has at most four such partners.
The recorded products and the terminal equal or adjacent products give
an exact expansion of a square modulus whenever the expression being squared
is linear in the angular input. Through depth $a(m,J)$ there are no nonzero
separated pairs, since the input arc meets at most two adjacent arcs at
each of these depths, up to null sets.

\subsection{The last dense depth}
Fix an input in \eqref{eq:class}. Choose the first maximizing index
$\lambda(x)\in\{0,\ldots,2^J-1\}$, temporarily omitting the last endpoint.
Keep this choice fixed in all angular decompositions. Set
$$
 u_h=c2^{-m}+2^{-(m+h)}\lfloor 2^{h-J}\lambda(x)\rfloor,\quad
 \Delta_h f=P_{u_h}f-P_{u_{h-1}}f\quad (1\le h\le J).
$$
Here and below the cutoff at $x$ is evaluated at $x$.
For every input supported in $I_{m,c}$ the initial prefix $P_{u_0}$ vanishes. At step $h$ a
nonzero increment uses the radial interval $I_{m+h,2i}$ when
$u_h=(2i+1)2^{-(m+h)}$. For fixed $h$ the output sets for these values
are disjoint and so are the input intervals. Hence
$\|\Delta_h f\|_2\le\|f\|_2$.

Set $\delta=(1+J)^{-8}$ and $K=\delta^{-1}$. We call the value $u_h(x)$
dense on a specified square containing $x$ if its level set in that square
has measure at least $\delta$ times the area of the square. At each depth
there are at most $K$ dense values per square. Let $b(x)$ be the last
$h\in\{1,\ldots,J\}$ at which $u_h(x)$ is dense on its square of side
$L_{m+h}$, or zero if there is none. Then
$$
 P_{u_J}g=P_{u_b}g+\sum_{h=1}^J\one_{\{b<h\}}\Delta_h g .
$$

\begin{lemma}\label{lem:tail}
The sum on the right has $L^2$ norm at most $C\|g\|_2$ uniformly in $m$.
\end{lemma}
\begin{proof}
Fix $h,i$, let $U$ be the inverse transform of $g$ on $I_{m+h,2i}$ and
$B=\{b<h,\ u_h=(2i+1)2^{-(m+h)}\}$. This set has density at most $\delta$
on every square of side $L_{m+h}$. Write $w=2^{-(m+h)}$. We prove
\begin{equation}\label{eq:sparse}
 \int_B |U|^2\lesssim(1+J)\sqrt\delta\,\|U\|_2^2 .
\end{equation}
Use the angular decomposition to depth $l_*=\lfloor(m+h)/2\rfloor$.
At each first separation $\tau=2^{-l}\ge\sqrt w$, so
$L_{m+h}\le\tau/w$. Lemma~\ref{lem:mixed} for one pair at a time and
bounded partner counts give a total at each depth of at most
$C\sqrt\delta\,\|U\|_2^2$ by orthogonality of the angular inputs.
There are at most $\max(0,l_*-a(m,J))\le5J+1$ contributing depths.

At the terminal depth $\sqrt w\le\tau\le\sqrt{2w}$, use the same windows
as in the proof of Lemma~\ref{lem:mixed}. On a terminal arc $D$ let $U_D$ be the inverse transform of $\one_D\widehat U$. Then
$\psi_y U_D$ has Fourier support of area $O(w\tau)$, whence
$\|\psi_y U_D\|_\infty^2\lesssim w\tau\|\psi_y U_D\|_2^2$.
Multiplying by $|B\cap R_y|\lesssim\delta V$ and integrating in $y$ gives
$\int_B|U_D|^2\lesssim\delta\|U_D\|_2^2$, since $w\tau V=\tau^2/w\le2$.
The same bound covers terminal depths zero and one. Each adjacent product
is bounded by half the sum of its two squares. This proves \eqref{eq:sparse}.
Summing squares in $i$ and using the triangle inequality in $h$ now gives
$C J\sqrt{1+J}\,\delta^{1/4}\|g\|_2\lesssim\|g\|_2$.
\end{proof}

\subsection{A common square size within a group}
For $J\ge16$ put $d=\lceil\sqrt J\rceil$. For
$s=0,d,2d,\ldots<J$, let $e_s=\min(s+d,J)$ and
$X_s=\{s<b\le e_s\}$. These output sets are pairwise disjoint. The first rule chooses the group
using a different spatial scale at each depth. We now use one common scale
for all the increments in the chosen group.
Fix a group and put $A_s=m+s$. On $X_s$ choose the last $s<h\le b$
at which $u_h(x)$ is dense on the square of side $L=L_{A_s+d}$ containing
$x$. Call this depth $b'(x)$, taking $b'=s$ if there is no such depth.
Decompose
\begin{equation}\label{eq:group}
 \begin{aligned}
 \one_{X_s}P_{u_b}f&=\one_{X_s}P_{u_s}f+H_s f+\lin_s f,\\
 H_s f&=\one_{X_s}(P_{u_{b'}}-P_{u_s})f,\quad
 \lin_s f=\one_{X_s}(P_{u_b}-P_{u_{b'}})f .
 \end{aligned}
\end{equation}
All these operators are linear in $f$ after freezing the selection for $g$.

The two terms involving dense values admit the following estimate.
\begin{equation}\label{eq:cheap}
 \norm{\one_{X_s}P_{u_s} f}_2+\|H_s f\|_2\lesssim(dK)^{1/100}\|f\|_2 .
\end{equation}
Indeed, a square of side $L_{A_s}$ meets at most four squares of side
$L_{m+h}$ for each $s<h\le e_s$, up to boundaries.
When $b=h$, the endpoint is among their dense values. Rounding those
endpoints down to depth $A_s$ gives a list of at most $4dK$ choices of
$u_s$. For $H_s$, on a square of the larger side $L$ and where $b'>s$,
there are at most $dK$ possibilities for $u_{b'}$ and as many for its
ancestor $u_s$. Both lists lie in $\mathcal D_{A_s+d}$. Where $b'=s$
the difference is zero. Apply Lemma~\ref{lem:lists} in each case.

For the remaining operator define
$$
 B_{h,i}=\{x\in X_s:b'<h\le b,\ u_h=(2i+1)2^{-(m+h)}\}.
$$
Then $\lin_s f$ is the sum over $s<h\le e_s$ and $i$ of the inverse transforms
of $f$ restricted to $I_{m+h,2i}$, localized to $B_{h,i}$.
Each $B_{h,i}$ occupies at most a fraction $\delta$ of every square of side
$L$, by the second stopping rule. If $h\le h'$, a fixed set $B_{h',k}$
can meet at most one $B_{h,i}$, because rounding $u_{h'}$ down to depth $m+h$
gives $u_h$. Explicitly, $\lfloor(2k+1)2^{h-h'}\rfloor$ must equal $2i+1$.
For each $i$ these intersections are disjoint in $k$ and their union is
contained in $B_{h,i}$. Thus they have exactly the incidence and density
properties in Lemma~\ref{lem:mixed}.

\section{Recursion without a multiplicative loss}\label{sec:rec}
\subsection{The contribution within angular intervals}
We show that for each group
\begin{equation}\label{eq:target}
 \|\lin_s g\|_2\le\left[M(d)+C(dK)^{1/100}+C\right]\|g\|_2 .
\end{equation}
The coefficient of $M(d)$ in this estimate will be important. Let
$$
 l_0=a(A_s,d),\quad
 l_1=\max(0,\lfloor(A_s-d)/2\rfloor).
$$
Divide the direction circle into intervals $D$ of depth $l_0$ with a common
origin to be chosen below. Consider the full prefix of the group,
$Z_s f=\one_{X_s}(P_{u_b}-P_{u_s})f$.
At each point of $X_s$ this prefix uses just one radial interval
$I_{A_s,i}$, starting at $u_s$. Its endpoint is on the relative grid
of depth $d$, even if the last group has fewer than $d$ steps.
Each angular input $g_D$ restricted to one of these radial intervals belongs
to the class in \eqref{eq:class} for $(A_s,d)$. Bounding the squared
selected value by the sum of squared maxima over all these intervals gives
$$
 \|Z_s g_D\|_2^2\le M(d)^2\sum_i\|\one_{I_{A_s,i}}g_D\|_2^2
 =M(d)^2\|g_D\|_2^2 .
$$
Here radial indicators act on $|\xi|-1$. Although the chosen radial
interval varies with $x$, the sum of squared maxima is taken before
integrating in $x$, so there is no factor for the number of intervals.
By $\lin_s=Z_s-H_s$, \eqref{eq:cheap}, and disjoint angular supports,
\begin{equation}\label{eq:inside}
 \sum_D\|\lin_s g_D\|_2^2
 \le\left[M(d)+C(dK)^{1/100}\right]^2\|g\|_2^2 .
\end{equation}
Estimating the two moving endpoints of $\lin_s$ separately by $M(d)$
would instead put $2M(d)$ inside the square.

\subsection{Separated directions and the boundary contribution}
If $l_0=0$, \eqref{eq:inside} suffices. Otherwise $A_s>8d$ and $l_1\ge l_0$.
Expand
$$
 |\lin_s g|^2-\sum_D|\lin_s g_D|^2
$$
by the first-separation decomposition of Section~\ref{sec:stop}, down to
depth $l_1$. All first separations at depths $l\le l_0$ are retained.
At $l>l_0$ retain a separated pair precisely when its depth-$l_0$
ancestors differ. All products in that pair then cross a coarse boundary.
When the ancestors agree, the entire product already occurs in the
subtracted square. The only terms still to be included are adjacent terminal
arcs with different such ancestors. This is an identity. Indeed, each pair of terminal arcs with different ancestors at level
$l_0$ occurs once, either in its first separated product or as an adjacent pair.
Pairs with the same ancestor cancel. Throughout, the same linear operator acts on
all angular pieces.

Take a retained separated pair $D_1,D_2$ at depth $l$. Expand the two
operators $\lin_s$ in depths $h,h'$ within the group. After interchanging
the two arcs if necessary let $h\le h'$. With $w=2^{-(m+h)}$ we have
$$
 \tau=2^{-l}\ge2^{-(A_s-d)/2}\ge\sqrt w,\quad
 \tau/w\ge 2^{(A_s+d)/2}=L .
$$
Use the coarser width $w$ for both families in Lemma~\ref{lem:mixed}.
For these fixed depths the input intervals are disjoint on each side, and
the output sets are the intersections $B_{h,i}\cap B_{h',k}$ from
Section~\ref{sec:stop}. Thus the sum of absolute integrals for this pair
of depths is at most $C\sqrt\delta\,\|g_{D_1}\|_2\|g_{D_2}\|_2$.
There are at most $d^2$ ordered depth pairs. As before each arc has at most
four partners and the number of contributing angular levels is bounded by
$\max(0,l_1-a(m,J))\le5J+1$. Summing gives an upper bound
\begin{equation}\label{eq:far}
 Cd^2(1+J)\sqrt\delta\,\|g\|_2^2
\end{equation}
for all separated contributions, uniformly in the common origin.

For the remaining adjacent pairs, let $E$ be the union of terminal arcs
abutting a boundary of the depth-$l_0$ partition.
Since each terminal arc has at most two neighbors, their contribution in
absolute integral is at most
$$
 C\sum_{\substack{D'\subset E\\D'\text{ terminal}}}
 \|\lin_s g_{D'}\|_2^2
 \le Cd^2\|\one_E g\|_2^2 .
$$
The last step uses $\|\lin_s\|_{2\to2}\le d$ by summing the single-depth
bounds. Translate the common origin by $j\pi 2^{-l_1}$ for
$0\le j<2^{l_1-l_0}$. The terminal grid is unchanged, and each terminal
arc meets a coarse boundary as an adjacent arc for at most two choices,
counting the two sides. Hence for some translation the last display is
at most $Cd^2 2^{l_0-l_1}\|g\|_2^2$. We have
$l_0-l_1\le 1-7d/2$. Together with \eqref{eq:inside} and \eqref{eq:far},
this proves \eqref{eq:target}, since
$d^2(1+J)\sqrt\delta+d^2 2^{-7d/2}$ is bounded by an absolute constant.

\subsection{Closing the induction}
\begin{proof}[Proof of Theorem~\ref{th:grid}]
Equations \eqref{eq:group}, \eqref{eq:cheap} and \eqref{eq:target} give
$\|\one_{X_s}P_{u_b}g\|_2\le[M(d)+C(dK)^{1/100}]\|g\|_2$.
The sets $X_s$ are disjoint, and the prefix is zero for $b=0$.
Lemma~\ref{lem:tail} and Plancherel for the one omitted right endpoint yield
\begin{equation}\label{eq:rec}
 M(J)\le C+\sqrt{\lceil J/d\rceil}
 \left[M(d)+C\{d(1+J)^8\}^{1/100}\right].
\end{equation}
For $N(J)=M(J)/\sqrt J$ and $J\ge16$, this implies
$$
 N(J)\le(1+CJ^{-1/2})N(\lceil\sqrt J\rceil)+CJ^{-1/8}.
$$
Indeed $d\le2\sqrt J$ and $\sqrt{d\lceil J/d\rceil/J}\le\sqrt{1+d/J}$.
The normalized cost of the lists is bounded by
$$
 C J^{-1/4}(J^{1/2}J^8)^{1/100}
 =C J^{-33/200}\le C J^{-1/8}.
$$ Iterate from $J_0=J$ with
$J_{i+1}=\lceil\sqrt{J_i}\rceil$ until $J_i<16$. At each preceding step
$J_{i+1}\le J_i/2$. Summing backwards gives absolute bounds for
$\sum J_i^{-1/2}$ and $\sum J_i^{-1/8}$. The product of the multiplicative
factors is bounded, as is the sum of the errors. The initial bound
$M(j)\le j+1$ for $j<16$ completes the induction. Take $m=c=0$.
\end{proof}

\section{Convergence through all radii}\label{sec:conv}

We include the passage from the grid to continuous radii, following
\cite[Section~5]{PTZ}. The final localization is the theorem of Carbery
and Soria \cite[Theorem~1]{CS}.

\begin{lemma}\label{lem:osc}
For $f\in L^2(\R^2)$ the sequence $S_{2^j}f$ tends to $f$ almost
everywhere as $j\to\infty$. For each $T>0$ one also has
$$
 \sum_{n=0}^\infty\int_{B(0,T)}
 \sup_{n\le R\le n+1}|S_R f-S_n f|^2
 \le 8\sqrt2\, T\|f\|_2^2 .
$$
\end{lemma}
\begin{proof}
Compare the dyadic cutoffs with smooth dilates of a multiplier equal to
one on the unit disk and supported in the disk of radius two. The smooth
operators converge at Lebesgue points by the approximate identity theorem,
and the differences are square summable in $L^2$ by disjointness of the
dyadic annuli.

For the second statement divide the frequency plane into four cones
according to the signed coordinate of largest modulus. In one cone use
orthogonal coordinates $(\eta,s)$ with $s\ge |\xi|/\sqrt2$, and write $g$
for the restriction of $\widehat f$ to that cone and $n<|\xi|\le n+1$.
With dual variables $(y,t)$, set $r=|\xi|$ and $s=\sqrt{r^2-\eta^2}$,
so $ds/dr=r/s\le\sqrt2$. Define
$$
 H_r(y,t)=\int g(\eta,s)e(y\eta+ts)\frac{r}{s}\dd\eta
$$
over the allowed section, with null boundary points disregarded.
Cauchy--Schwarz removes the variable upper limit because $R-n\le1$.
$$
 \sup_{n\le R\le n+1}\left|\int_n^R H_r(y,t)\dd r\right|^2
 \le\int_n^{n+1}|H_r(y,t)|^2\dd r.
$$
For fixed $t$ the integral of the right side in $y$ is bounded by
$\sqrt2\,\|g\|_2^2$ by Plancherel, since one factor of $r/s$ is absorbed
in the change back to $s$. Integrate over $|t|\le T$, combine four cones
by Cauchy--Schwarz and sum over $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ae}]
Suppose first that $f$ is square integrable with the global weighted
condition. Set $N=2^J$, $g(\eta)=N^2\widehat f(N\eta)\one_\A(\eta)$.
For $n=N+k$ the difference $S_nf(x)-S_Nf(x)$ equals $P_{k/N}g(Nx)$.
The squared norm in $x$ gains a factor $N^{-2}$ while
$\|g\|_2^2=N^2\int_{N<|\xi|\le2N}|\widehat f(\xi)|^2\dd\xi$.
Thus \eqref{eq:grid} gives
$$
 \norm{\max_{N\le n\le2N,\ n\in\Z}|S_nf-S_Nf|}_2^2
 \lesssim J\int_{N<|\xi|\le2N}|\widehat f(\xi)|^2\dd\xi .
$$
The right sides are summable for $J\ge1$. Thus the oscillations on the
integer grids tend to zero almost everywhere. Lemma~\ref{lem:osc} first
gives convergence through the integers and then through all real radii
on a countable exhaustion by balls. The truncated integrals are jointly
continuous in position and finite radius by local integrability of the
Fourier transform, so the suprema are measurable.

For $2\le p<4$ and $f$ satisfying \eqref{eq:local}, fix a ball and choose
$\phi\in C_c^\infty$ equal to one on a neighborhood of that ball.
The global argument applies to $\phi f\in L^2$. Since $(1-\phi)f$ vanishes
on an open neighborhood of the ball, \cite[Theorem~1]{CS} gives
$S_R((1-\phi)f)\to0$ almost everywhere there. The convolution definition
agrees with the integral definition on $\phi f$ by compact support and
Fubini. For $p>2$ the map $R\mapsto\mathcal F^{-1}\one_{\{|\xi|\le R\}}$
is continuous in $L^{p'}$ for $R>0$, by dilation of the unit disk kernel.
H\"older's inequality therefore identifies the convolution for every radius
with the continuous representative in $R$. Taking a countable exhaustion
by balls proves the theorem.
\end{proof}

The geometric step in Lemma~\ref{lem:mixed} is specific to the plane.
The area factor $w^2/\tau$ cancels the area of the spatial rectangle after
taking square roots. In higher dimensions the two radial constraints leave
additional transverse variables, so this argument does not give the
corresponding higher-dimensional conclusion.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}